\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[textwidth=6.18in,textheight=8.83in,headheight=14pt,
            headsep=17pt,footskip=26pt]{geometry}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Relative inradii of convex covers},
  pdfauthor={Yi Wang},
  pdfsubject={Ambrus's conjecture on translative coverings},
  pdfkeywords={convex covering, relative inradius, affine plank problem, linear programming}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\zero}{\mathbf 0}
\newcommand{\words}{\mathcal S}
\newcommand{\Om}{\Omega}
\newcommand{\sub}[3]{#1[#2\gets #3]}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\intr}{int}
\DeclareMathOperator{\aff}{aff}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Relative inradii of convex covers\par}
  \smallskip
  {\large Yi Wang\par}
\end{center}
\begin{abstract}
We prove Ambrus's conjecture on translative coverings. If translates of
finitely many convex sets cover a convex body \(K\) in \(\R^d\), the sum of
their \(K\)-inradii is at least one.
The key step is to use dual multipliers for the largest
inscribed homothet of \(K\) to turn the facet inequalities of a polytope
into a balanced family of affine functions. This permits the integration
argument for the affine plank problem to work with any finite number of
facets per piece. Outer approximation includes nonclosed and
lower-dimensional pieces.
\end{abstract}

\section{The covering inequality}\label{sec:intro}

Let \(K\subset\R^d\), \(d\ge 1\), be a convex body, that is, a compact
convex set with nonempty interior. For a nonempty set \(C\subseteq\R^d\)
define its \emph{\(K\)-inradius} by
\[
 r_K(C)=\sup\{t\ge 0:\ x+tK\subseteq C\ \text{for some }x\in\R^d\}.
\]

\begin{theorem}[Ambrus's conjecture]\label{thm:main}
Let \(C_1,\ldots,C_n\) be convex sets in \(\R^d\). If there are vectors
\(x_1,\ldots,x_n\in\R^d\) such that
\[
 K\subseteq\bigcup_{i=1}^n (x_i+C_i),
 \qquad\text{then}\qquad
 \sum_{i=1}^n r_K(C_i)\ge 1 .
\]
\end{theorem}

This is Conjecture~2 of Ambrus~\cite{Ambrus}. The body \(K\) may be
asymmetric, the pieces may overlap, and no boundedness or closedness is
required of them. For planks the theorem gives the relative width
inequality proposed by Bang~\cite{Bang}, proved for centrally symmetric
bodies by Ball~\cite{Ball}. For Euclidean balls it gives the inradius
inequality of Kadets~\cite{Kadets} in finite dimensions. Earlier results
for general \(K\) include the partition theorems of Akopyan and
Karasev~\cite{AK} and the contact-pair criterion of Ambrus~\cite{Ambrus}.

\paragraph{Method and provenance.}
The proof adapts the integration argument of the Hexagon preprint
\emph{Bang's conjecture is true}~\cite{Hexagon}. For a plank of
positive width, two affine functions measure violations of the two
defining inequalities. Together with the constant \(1\), they sum to
zero, and their separate maxima over \(K\) sum to the reciprocal of
the relative width. These identities relate the integrals of
log-concave densities indexed by a product of three-element sets.

We obtain both identities for a general polytope from a single linear
program. Facets with zero dual weight may be omitted, since this only
enlarges the region on which all remaining inequalities hold. We prove
the resulting product inequality for finite sets of arbitrary and
possibly different sizes, including the analytic and linear algebra
steps of~\cite{Hexagon}. Finally, we approximate the covering sets
from outside while keeping \(K\) fixed.

\section{Affine functions from a linear program}\label{sec:lp}

For each \(1\le i\le n\) let \(S_i\) be a finite set of indices called
\emph{letters}, with a distinguished letter \(0\) and a nonempty set
\(S_i^*=S_i\setminus\{0\}\) of \emph{active} letters. The neutral letter
\(0\) will let us omit a constraint in a given coordinate.

\begin{proposition}[Finite families of affine functions]\label{prop:product}
Let \(p_i>0\) and let \(Y_{i,s}\colon\R^d\to\R\), \(s\in S_i\), be
affine functions satisfying
\begin{equation}\label{eq:identities}
 Y_{i,0}\equiv 1,\qquad
 \sum_{s\in S_i}Y_{i,s}\equiv0,\qquad
 \sum_{s\in S_i}\max_{z\in K}Y_{i,s}(z)=\frac{1}{p_i}.
\end{equation}
If for every \(z\in K\) there exists \(i\) with
\begin{equation}\label{eq:cover}
              Y_{i,s}(z)\le 0\qquad\text{for all }s\in S_i^*,
\end{equation}
then \(\sum_i p_i\ge 1\).
\end{proposition}

We first show how to realize these hypotheses. Translating \(K\) and
the entire cover together, we may suppose that \(0\in\intr K\).
Indeed, \(r_K(C)\) is invariant under independent translations of \(K\)
and \(C\). Write \(h_K(u)=\max_{z\in K}\ip{u}{z}\), which is strictly
positive for \(u\ne 0\) in this normalization.

\begin{lemma}[Dual certificate]\label{lem:dual}
Let \(P=\{z:\ip{u_s}{z}\le b_s,\ 1\le s\le m\}\) be a bounded
full-dimensional polytope, with \(u_s\ne0\). For \(r=r_K(P)\) there
are numbers \(a_s\ge0\) satisfying
\begin{equation}\label{eq:dual}
 \sum_s a_s u_s=0,\qquad
 \sum_s a_s h_K(u_s)=1,\qquad
 \sum_s a_s b_s=r .
\end{equation}
\end{lemma}

\begin{proof}
The inradius is the optimum of the linear program
\begin{equation}\label{eq:lp}
 \text{maximize } t
 \quad\text{subject to}\quad
 \ip{u_s}{x}+t h_K(u_s)\le b_s\ (1\le s\le m),\qquad t\ge0 .
\end{equation}
Indeed these constraints express \(x+tK\subseteq P\).
Small positive scales are feasible since \(P\) has interior and \(K\)
is bounded. All feasible pairs satisfy \(x\in P\) and
\(t\le\diam(P)/\diam(K)\), so compactness gives a maximizer \((x_*,r)\)
with \(r>0\). Multiplying the constraints by any nonnegative weights
satisfying the first two identities in~\eqref{eq:dual} gives the dual
bound \(t\le\sum_s a_s b_s\).

To see directly that this bound is attained, let \(I\) index the tight
constraints at \((x_*,r)\). At least one constraint is tight, since
otherwise \(r\) could be increased. We claim that
\(0\in\conv\{u_s:s\in I\}\). If not, the closest point \(w\) of this
convex hull to \(0\) satisfies
\(\ip{w}{u_s}\ge\|w\|^2>0\) for every \(s\in I\), by minimizing the
squared norm along the segment from \(w\) to \(u_s\). Replacing \(x_*\)
by \(x_*-\varepsilon w\) makes all tight constraints strict, and for
small \(\varepsilon>0\) the other finitely many stay strict. One could
then increase \(r\), a contradiction.

Choose convex weights \(\beta_s\) supported on \(I\) with
\(\sum_s\beta_s u_s=0\), and put
\(a_s=\beta_s/\sum_j\beta_j h_K(u_j)\).
The denominator is positive. The first two identities follow immediately,
and summing the tight equalities with these weights gives the third.
\end{proof}

\begin{proof}[Reduction of the polytope case to Proposition~\ref{prop:product}]
Suppose the sets \(P_i=x_i+C_i\) are full-dimensional polytopes.
Apply Lemma~\ref{lem:dual} to each \(P_i\), indexing its data by \(i,s\).
Put \(p_i=r_K(P_i)\) and \(S_i^*=\{s:a_{i,s}>0\}\), nonempty by
\eqref{eq:dual}. Adjoin the neutral letter and set
\begin{equation}\label{eq:letters}
 Y_{i,0}=1,\qquad
 Y_{i,s}(z)=\frac{a_{i,s}}{p_i}\bigl(\ip{u_{i,s}}{z}-b_{i,s}\bigr)
 \quad(s\in S_i^*).
\end{equation}
The first and third identities in~\eqref{eq:dual} give
\(\sum_{s\in S_i^*}Y_{i,s}(z)=-1\). Taking each maximum separately gives
\[
 \sum_{s\in S_i}\max_K Y_{i,s}
 =1+\frac{1}{p_i}\sum_{s\in S_i^*}a_{i,s}
             \bigl(h_K(u_{i,s})-b_{i,s}\bigr)
 =1+\frac{1-p_i}{p_i}=\frac1{p_i}.
\]
Every point of \(P_i\) satisfies all retained inequalities. Thus the
original cover gives~\eqref{eq:cover}, even when some defining
inequalities were discarded. Proposition~\ref{prop:product} applies.
\end{proof}

\section{Integrals over boxes}\label{sec:boxes}

We now prove Proposition~\ref{prop:product}. The construction follows
\cite[Sections 4--7]{Hexagon}. A \emph{word} is a point of
\(\words=\prod_{i=1}^n S_i\). Write \(\zero\) for the all-neutral
word and \(\Om=\prod_i S_i^*\) for the \emph{complete} words.
Given \(T>0\) and \(\sigma\in\words\), define
\begin{align*}
 H_\sigma(x)&=\max_{z\in K}\sum_{i=1}^n x_i Y_{i,\sigma_i}(z),
 &\rho_\sigma(x)&=\exp(-H_\sigma(x))\qquad(x\in\R^n),\\
 Q_\sigma&=\prod_{i=1}^n[0,T_i],
 &W_\sigma(T)&=\int_{Q_\sigma}\rho_\sigma(x)\dd x ,
\end{align*}
where \(T_i=T\) for \(\sigma_i\ne0\) and \(T_i=\infty\) otherwise,
with \([0,\infty)\) understood. The target estimate is
\begin{equation}\label{eq:target}
 1+\sum_{\omega\in\Om}\frac1{W_\omega(T)}
       \ \ge\ \frac1{\sum_i p_i}\qquad(T>0).
\end{equation}
Only the identities~\eqref{eq:identities} enter this estimate. We first
explain why the cover makes the extra sum on the left tend to zero.

Each \(H_\sigma\) is a maximum of linear forms, hence convex, subadditive
and positively homogeneous. For \(C=\max_{i,s}\max_{z\in K}|Y_{i,s}(z)|\)
we have \(|H_\sigma(x)-H_\sigma(y)|\le C\sum_i|x_i-y_i|\).
Also
\begin{equation}\label{eq:neutral}
 H_\sigma(x)=\sum_{i:\sigma_i=0}x_i+
            \max_{z\in K}\sum_{i:\sigma_i\ne0}x_iY_{i,\sigma_i}(z).
\end{equation}
Every neutral coordinate contributes a factor
\(\int_0^\infty e^{-s}\dd s=1\). Thus \(0<W_\sigma(T)<\infty\)
and \(W_\zero(T)=1\).

\begin{lemma}\label{lem:divergence}
Under~\eqref{eq:cover}, \(W_\omega(T)\to\infty\) as \(T\to\infty\)
for every \(\omega\in\Om\).
\end{lemma}

\begin{proof}
The set
\(E=\{(Y_{1,\omega_1}(z),\ldots,Y_{n,\omega_n}(z)):z\in K\}\)
is compact and convex since the map is affine. By~\eqref{eq:cover}
it misses the open positive orthant. We need a separating vector
\(q\ge0\) with \(\|q\|_\infty=1\) and
\(H_\omega(q)=\max_{y\in E}q\cdot y\le0\).

For completeness, let \(\varepsilon>0\) and minimize
\(\sum_i(\varepsilon-y_i)_+^2\) on \(E\), where \(s_+=\max(s,0)\).
At a minimizer \(y^*\) put \(b_i=(\varepsilon-y_i^*)_+\).
Then \(b\ne0\), and the derivative along each segment from \(y^*\)
to \(y\in E\) gives \(-2b\cdot(y-y^*)\ge0\). Consequently
\[
  b\cdot y\le b\cdot y^*\le\varepsilon\sum_i b_i .
\]
A limit point of \(b/\|b\|_\infty\) as \(\varepsilon\downarrow0\)
is the required \(q\).

Subadditivity gives \(H_\omega(x+kq)\le H_\omega(x)\) for \(k\ge0\).
For integers \(0\le k<\lfloor T\rfloor\), the cubes
\(kq+[0,1]^n\) lie in \([0,T]^n\) and have disjoint interiors,
since some coordinate of \(q\) is \(1\). Each carries at least the
integral over the first cube, so
\(W_\omega(T)\ge\lfloor T\rfloor W_\omega(1)\).
\end{proof}

\section{The inequality for a single box}\label{sec:face}

Fix \(T\) and a word, temporarily suppressing both in the notation.
For \(a\in\R^n\) with \(a_i<T_i\), let
\[
 Q(a)=\prod_i[a_i,T_i],\qquad F(a)=\int_{Q(a)}\rho(x)\dd x .
\]
Allowing negative \(a_i\) places \(0\) in the interior of the parameter
domain. Define \(J_i(a)\) and \(J_{ij}(a)\) to be the integrals of
\(\rho\) over the faces of \(Q(a)\) where \(x_i=a_i\) and where
\(x_i=a_i,\ x_j=a_j\), respectively, with \(i\ne j\).
We integrate in the free coordinates and use evaluation on a point.
Set
\[
 W=F(0),\quad A_i=J_i(0),\quad A_{ij}=J_{ij}(0),\qquad
 B_i=\int_{Q(0)\cap\{x_i=0\}}\rho(x)\,\partial_i^+H(x)\dd x_{\widehat i}.
\]
Here \(\partial_i^+ H(x)=\lim_{t\downarrow0}(H(x+te_i)-H(x))/t\)
exists by convexity, is measurable as a limit of continuous functions,
and has absolute value at most \(C\). All the integrals are finite by
\eqref{eq:neutral}, and \(A_i,A_{ij}>0\). The \(B_i\) may have either
sign. If \(\sigma_i=0\), then \(A_i=B_i=W\) and \(A_{ij}=A_j\).

\begin{lemma}\label{lem:log}
The function \(F\) is positive, continuously differentiable and
log-concave on its domain.
\end{lemma}

\begin{proof}
In an integrated neutral coordinate the factor is \(e^{-a_i}\), and
on a face fixing that coordinate it is again \(e^{-a_i}\). The
remaining integrals are over finite intervals with continuous
integrands. In particular \(F,J_i,J_{ij}\) are continuous, \(F>0\),
and the fundamental theorem of calculus gives
\begin{equation}\label{eq:partials}
 \partial_i F=-J_i,\qquad \partial_j J_i=-J_{ij}\quad(j\ne i).
\end{equation}

We include the needed case of Pr\'ekopa's marginal theorem~\cite{Prekopa}.
The neutral factors have affine logarithms, so it suffices to integrate
the active variables. Starting with the positive log-concave density
on those variables, integrate one coordinate at a time. More precisely,
if \(f(p,x)>0\) is continuous and log-concave on \(D\times\R\), where
\(D\) is convex, then
\[
             (p,\alpha)\longmapsto\int_\alpha^T f(p,x)\dd x
             \quad(\alpha<T)
\]
is continuous and log-concave. Here \(p\) collects both the previously
introduced lower limits and the remaining free variables.

To prove the assertion take two inputs \((p,\alpha),(q,\beta)\) and
denote their integrals by \(U,V\). For \(0\le s\le1\) define \(x(s),y(s)\)
by
\[
 \int_\alpha^{x(s)}f(p,x)\dd x=sU,\qquad
 \int_\beta^{y(s)}f(q,y)\dd y=sV .
\]
Positivity gives increasing differentiable functions with
\(x'=U/f(p,x)\), \(y'=V/f(q,y)\). For \(0<\theta<1\), put
\(p_\theta=(1-\theta)p+\theta q\) and \(w=(1-\theta)x+\theta y\).
Log-concavity and the weighted arithmetic--geometric mean inequality give
\[
 f(p_\theta,w)w'
 \ge f(p,x)^{1-\theta} f(q,y)^\theta
            (x')^{1-\theta}(y')^\theta
 = U^{1-\theta}V^\theta .
\]
As \(s\) runs from \(0\) to \(1\), \(w\) runs from
\((1-\theta)\alpha+\theta\beta\) to \(T\). Integration proves the
claim. Iterating it proves log-concavity of \(F\).
\end{proof}

\begin{lemma}[Face inequality]\label{lem:face}
For every \(v\in\R^n\),
\begin{equation}\label{eq:face}
   \frac{(\sum_i A_i v_i)^2}{W}
      \ \ge\ \sum_i B_i v_i^2+\sum_{i\ne j}A_{ij}v_iv_j ,
\end{equation}
where the second sum runs over ordered pairs.
\end{lemma}

\begin{proof}
Write \(J=(J_i)_i\), \(A=(A_i)_i\), and let \(M\) be the symmetric
matrix with \(M_{ii}=B_i\) and \(M_{ij}=A_{ij}\) for \(i\ne j\).
We first prove that for each fixed \(u\ge0\), as \(t\downarrow0\),
\begin{equation}\label{eq:expansion}
 F(tu)=W-tA\cdot u+o(t),\qquad J(tu)=A-tMu+o(t).
\end{equation}
The first formula follows from~\eqref{eq:partials}. For the second,
move the \(i\)-th face first, keeping the other limits fixed. On
\(x_i=0\) the difference quotient
\[
 \frac{\rho(x+tu_i e_i)-\rho(x)}{t}
    \longrightarrow -u_i\rho(x)\,\partial_i^+H(x)
\]
has absolute value at most \(Cu_i e^{Cu_i}\rho(x)\) for \(0<t\le1\),
by the Lipschitz bound on \(H\). Dominated convergence gives
\(J_i(tu_i e_i)=A_i-tu_iB_i+o(t)\). Next adjust all the other limits.
By~\eqref{eq:partials} and continuity,
\begin{align*}
 J_i(tu)-J_i(tu_i e_i)
 &=-\int_0^t\sum_{j\ne i}u_j
       J_{ij}\bigl(tu_i e_i+s(u-u_i e_i)\bigr)\dd s\\
 &=-t\sum_{j\ne i}u_j A_{ij}+o(t).
\end{align*}
This proves~\eqref{eq:expansion} without a second derivative of \(H\).

The function \(-\log F\) is convex by Lemma~\ref{lem:log}, and its
gradient \(G=J/F\) is monotone. Indeed, adding the supporting plane
inequalities at \(a\) and \(b\) gives
\((a-b)\cdot(G(a)-G(b))\ge0\). A signed direction \(v\) need not be
admissible in~\eqref{eq:expansion}. Write \(v=v^+-v^-\), where
\(v_i^\pm=(\pm v_i)_+\), and apply monotonicity to \(a=tv^+\), \(b=tv^-\).
After multiplying by \(F(a)F(b)/t>0\) we get
\[
 0\le v\cdot\bigl(F(b)J(a)-F(a)J(b)\bigr)
   =t\bigl((A\cdot v)^2-Wv^{\mathsf T}Mv\bigr)+o(t).
\]
Both expansions used here are along nonnegative directions. Dividing
by \(t\) and passing to the limit yields~\eqref{eq:face}.
\end{proof}

\section{Summation over the product}\label{sec:sum}

Restore the word \(\sigma\) in the notation, keeping \(T>0\) fixed.
Write \(\sub{\sigma}{i}{s}\) for the word obtained by replacing
\(\sigma_i\) by \(s\). The set of such words as \(s\) runs over \(S_i\)
is an \(i\)-\emph{line}. All its words have the same face \(x_i=0\)
with the same density there. By~\eqref{eq:neutral},
\begin{equation}\label{eq:common}
 A_i(\sigma)=W_{\sub{\sigma}{i}{0}},\qquad
 A_{ij}(\sigma)=W_{\sigma[i\gets0,j\gets0]} .
\end{equation}
In particular \(A_i(\zero)=1\), and \(A_{ij}\) is constant on each
two-dimensional slice in which only \(\sigma_i,\sigma_j\) vary.

\begin{lemma}\label{lem:line}
For every \(i\)-line \(\ell\),
\[
 \sum_{\sigma\in\ell}B_i(\sigma)\ge0,\qquad
 \sum_{\sigma\in\ell}B_i(\sigma)=\frac1{p_i}
           \quad\text{if }\zero\in\ell .
\]
\end{lemma}

\begin{proof}
Fix \(x\) on the common face. Choose a maximizer \(z_*\in K\) of
\(\sum_{j\ne i}x_j Y_{j,\sigma_j}(z)\). The same point maximizes
the defining expression for \(H_\sigma(x)\) for every \(\sigma\in\ell\).
For \(t>0\), using \(z_*\) as a competitor gives
\[
 H_\sigma(x+te_i)\ge H_\sigma(x)+tY_{i,\sigma_i}(z_*).
\]
Thus the sum of the right derivatives over the line is at least
\(\sum_{s\in S_i}Y_{i,s}(z_*)=0\). Multiplication by the common density
and integration give the first assertion. On the line through \(\zero\),
all other letters are neutral, so for \(x_i=0\) and \(t\ge0\),
\[
 H_\sigma(x+te_i)=\sum_{j\ne i}x_j+t\max_KY_{i,\sigma_i}.
\]
The common face has mass one. Summing \(B_i(\sigma)=\max_KY_{i,\sigma_i}\)
and using~\eqref{eq:identities} proves the second assertion.
\end{proof}

For any array \(g\colon\words\to\R\) define the line sums and their
weighted sum by
\[
 (D_i g)(\sigma)=\sum_{s\in S_i}g(\sub{\sigma}{i}{s}),\qquad
 (Lg)(\sigma)=\sum_i A_i(\sigma)(D_i g)(\sigma).
\]
The same array will supply all the directions used in~\eqref{eq:face}.

\begin{lemma}\label{lem:energy}
Every array \(g\) satisfies
\begin{equation}\label{eq:energy}
 \sum_{\sigma\in\words}\frac{(Lg)(\sigma)^2}{W_\sigma}
       \ \ge\ \sum_{i=1}^n\frac{(D_i g)(\zero)^2}{p_i}.
\end{equation}
\end{lemma}

\begin{proof}
Apply~\eqref{eq:face} at \(\sigma\) with \(v_i=(D_i g)(\sigma)\)
and sum over all words. For a fixed \(i\), \(D_i g\) is constant on
each \(i\)-line. Lemma~\ref{lem:line} makes the sum of the diagonal
terms on every such line nonnegative and gives exactly the \(i\)-th
term on the right of~\eqref{eq:energy} on the line through \(\zero\).

For fixed \(i\ne j\), hold the remaining letters fixed and denote the
entries of this slice by \(g_{st}\), \(s\in S_i,\ t\in S_j\).
By~\eqref{eq:common} the coefficient \(A_{ij}\) is a positive constant
on the slice. The sum of the products multiplying it is
\[
 \sum_{s,t}\left(\sum_{s'}g_{s't}\right)
            \left(\sum_{t'}g_{st'}\right)
  =\left(\sum_t\sum_{s'}g_{s't}\right)
   \left(\sum_s\sum_{t'}g_{st'}\right)
  =\left(\sum_{s,t}g_{st}\right)^2 .
\]
This is nonnegative for rectangular slices of any size. Dropping these
contributions yields~\eqref{eq:energy}.
\end{proof}

\begin{lemma}\label{lem:range}
There is an array \(g\) with \(Lg=b\), where
\[
 b(\sigma)=
 \begin{cases}
  1 & \sigma=\zero,\\
  (-1)^{n+1} & \sigma\in\Om,\\
  0 & \text{otherwise}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
With the usual inner product \(\ip{f}{g}=\sum_\sigma f(\sigma)g(\sigma)\),
grouping by lines gives
\[
 \ip{f}{Lg}
   =\sum_i\sum_{\ell\text{ an }i\text{-line}}
       A_i(\ell)\left(\sum_{\sigma\in\ell}f(\sigma)\right)
                 \left(\sum_{\sigma\in\ell}g(\sigma)\right).
\]
Here \(A_i(\ell)\) denotes the common value on the line. Thus \(L\)
is symmetric, and positivity of every \(A_i(\ell)\) shows, by taking
\(g=f\), that each \(f\in\ker L\) has all line sums zero. The converse
follows from the definition of \(L\).

For such an \(f\), an entry with a neutral \(i\)-th letter equals minus
the sum of the entries obtained by replacing it by each active letter
in \(S_i^*\). Apply this rule to \(f(\zero)\) in the order \(1,\ldots,n\).
Each complete word occurs once, giving
\[
               f(\zero)=(-1)^n\sum_{\omega\in\Om}f(\omega).
\]
Hence \(\ip{f}{b}=0\). Since \(\operatorname{im}L=(\ker L)^\perp\)
for a symmetric matrix, the required array exists.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:product}]
Take \(g\) from Lemma~\ref{lem:range} and put \(d_i=(D_i g)(\zero)\).
Since \(A_i(\zero)=1\), we have \(\sum_i d_i=(Lg)(\zero)=1\).
Using \(W_\zero=1\), Lemma~\ref{lem:energy} and Cauchy--Schwarz give
\[
  1+\sum_{\omega\in\Om}\frac1{W_\omega(T)}
    =\sum_{\sigma\in\words}\frac{b(\sigma)^2}{W_\sigma(T)}
    \ge\sum_i\frac{d_i^2}{p_i}
    \ge\frac{(\sum_i d_i)^2}{\sum_i p_i}
    =\frac1{\sum_i p_i}.
\]
This proves~\eqref{eq:target}. The array may depend on \(T\), but
it no longer occurs in the two outer expressions. Under~\eqref{eq:cover}
each of the finitely many reciprocal integrals tends to zero by
Lemma~\ref{lem:divergence}. Thus \(\sum_i p_i\ge1\).
\end{proof}

\section{Outer approximation}\label{sec:limit}

It remains to transfer the polytope case to the original sets. Write
\(B\) for the closed Euclidean unit ball. We continue to assume
\(0\in\intr K\).

\begin{lemma}\label{lem:approx}
For every nonempty convex set \(D\) one has \(r_K(\overline D)=r_K(D)\).
If \(D\) is also compact, there are bounded full-dimensional
polytopes \(P_m\) with
\[
 D\subseteq\intr P_m\subseteq P_m\subseteq D+m^{-1}B,\qquad
                 r_K(P_m)\longrightarrow r_K(D).
\]
\end{lemma}

\begin{proof}
If \(D\) has empty interior, it lies in a proper affine subspace,
since otherwise it contains a full-dimensional simplex. The same
subspace contains \(\overline D\), so both radii are zero. Otherwise
choose \(y\in\intr D\). For \(z\in\overline D\) and \(0<\delta<1\)
we have \((1-\delta)z+\delta y\in D\). Indeed, take \(z_j\in D\) with
\(z_j\to z\) and write
\[
 (1-\delta)z+\delta y
   =(1-\delta)z_j+\delta\left(y+\frac{1-\delta}{\delta}(z-z_j)\right).
\]
For large \(j\) the point in parentheses belongs to \(D\).
Contracting any \(x+tK\subseteq\overline D\) about \(y\) therefore
gives a copy of scale \((1-\delta)t\) in \(D\). Letting
\(\delta\downarrow0\) and using monotonicity gives the first assertion.

Now suppose \(D\) is compact. Fix a closed cube \(R\) with
\(D+B\subseteq\intr R\) and put \(\eta=1/m\). For each \(y\in R\)
with \(\dist(y,D)\ge\eta\) choose a nearest point \(z\in D\) and put
\(u=(y-z)/\|y-z\|\). Minimization along the segments in \(D\) starting
at \(z\) gives \(\ip{u}{z}=h_D(u)=\max_{w\in D}\ip{u}{w}\).
Thus the open half-space
\[
        \{w:\ip{u}{w}>h_D(u)+\eta/2\}
\]
contains \(y\) and misses \(D+(\eta/2)B\). The points of \(R\) at
distance at least \(\eta\) from \(D\) form a compact set. Choose a
finite subcover by these half-spaces and intersect their closed
complements with \(R\). The resulting polytope \(P_m\) contains
\(D+(\eta/2)B\) and lies in \(D+\eta B\).

By monotonicity \(r_m=r_K(P_m)\ge r_K(D)\). Choose \(x_m+r_mK\subseteq P_m\)
as in~\eqref{eq:lp}. The \(x_m\) lie in \(R\), and
\(r_m\le\diam(R)/\diam(K)\). On a subsequence realizing the upper
limit of the radii, pass to a further subsequence with \(x_m\to x\)
and \(r_m\to r\). For each \(z\in K\), the point \(x_m+r_mz\) has
distance at most \(1/m\) from \(D\), so \(x+rz\in D\). Hence
\(r\le r_K(D)\), proving convergence even when \(r_K(D)=0\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Put \(D_i=K\cap(x_i+C_i)\) and discard the empty intersections.
Their closures are compact convex sets covering \(K\). Apply
Lemma~\ref{lem:approx} to get outer polytopes \(P_{i,m}\) for
\(\overline{D_i}\). For each \(m\) they cover \(K\), so the polytope
case gives \(\sum_i r_K(P_{i,m})\ge1\). Taking the limit over the finite index set \(I=\{i:D_i\ne\varnothing\}\) gives
\[
 1\le\sum_{i\in I} r_K(\overline{D_i})
    =\sum_{i\in I} r_K(D_i)\le\sum_{i=1}^n r_K(C_i).
\]
Only radii of full-dimensional polytopes were used as divisors.
\end{proof}

\section{Consequences}\label{sec:consequences}

\paragraph{Planks.}
Let \(u\) be a unit vector and
\(P=\{z:a\le\ip{u}{z}\le b\}\), where \(a\le b\). Projection onto
\(u\) gives
\[
      r_K(P)=\frac{b-a}{h_K(u)+h_K(-u)} .
\]
Indeed the projected interval of a translate of \(tK\) has length
\(t(h_K(u)+h_K(-u))\), and the interval can be placed anywhere by
translation. Theorem~\ref{thm:main} therefore gives Bang's affine
plank inequality. Replacing each denominator by the minimum width of
\(K\) yields the classical absolute width bound~\cite{Bang}.

\begin{corollary}[Subadditivity of the relative inradius]\label{cor:count}
If \(X\subseteq\R^d\) is covered by finitely or countably many convex
sets \(C_i\), then \(r_K(X)\le\sum_i r_K(C_i)\).
\end{corollary}

\begin{proof}
First suppose \(X=K\) and the cover is countable. Clip and close as
above, ignoring empty intersections. For any \(\varepsilon>0\),
Lemma~\ref{lem:approx} gives polytopes \(P_i\) whose interiors contain
the respective closed pieces and with
\(r_K(P_i)\le r_K(C_i)+\varepsilon 2^{-i}\), \(i\ge1\).
Compactness gives a finite subcover by these interiors. Applying
Theorem~\ref{thm:main} to the corresponding polytopes yields
\(1\le\sum_i r_K(C_i)+\varepsilon\). Let \(\varepsilon\downarrow0\).
For general \(X\) the case \(r_K(X)=0\) is immediate. Otherwise
every copy \(x+tK\subseteq X\) with \(t>0\) is covered. Applying
the result to the sets \((C_i-x)/t\) gives
\(t\le\sum_i r_K(C_i)\). Taking the supremum proves the claim.
\end{proof}

For \(K=B\), Corollary~\ref{cor:count} gives the finite-dimensional
case of Kadets's theorem~\cite{Kadets}, whose original statement also
allows infinite-dimensional Hilbert spaces.

\begin{corollary}[Homogeneous functionals]\label{cor:functional}
Let \(g\) be a nonnegative real-valued functional on nonempty compact
convex sets in \(\R^d\), monotone under inclusion, translation invariant
and positively homogeneous of degree one. For any finite cover of such
a set \(X\) by nonempty compact convex sets \(X_i\),
\[
                       g(X)\le\sum_i g(X_i).
\]
\end{corollary}

\begin{proof}
For full-dimensional \(X\), every inclusion \(y+tX\subseteq X_i\)
gives \(g(X_i)\ge t\,g(X)\). Taking suprema and applying
Theorem~\ref{thm:main} with \(K=X\) gives the result. If
\(0<\dim X<d\), intersect the pieces with \(\aff X\), discard empty
intersections, and use the theorem in this affine space. The homothets
there are still translates of \(tX\) in \(\R^d\). For a singleton,
translation invariance and homogeneity give \(g(X)=0\).
\end{proof}

This formulation appears in the abstract of Lawrence's withdrawn
preprint~\cite{Lawrence}. It is equivalent to Theorem~\ref{thm:main}
for finite covers. Indeed \(g=r_K\) has the stated properties on
compact convex sets and \(r_K(K)=1\) by diameter. Applying
Corollary~\ref{cor:functional} to the closed clipped pieces and using
Lemma~\ref{lem:approx} recovers the theorem for arbitrary convex pieces.

\end{document}